\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Accumulation and order types of diagonal F-pure thresholds},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\fpt}{\operatorname{fpt}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\calD}{\mathcal D}
\newcommand{\calT}{\mathcal T}
\newcommand{\cut}[2]{\langle #1\rangle_{#2}}
\newcommand{\digit}[2]{[#1]_{#2}}
\newcommand{\term}{\Z[1/p]}

\begin{document}
\title[Diagonal $F$-pure thresholds]{Accumulation and order types of diagonal $F$-pure thresholds}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex developed the mathematical arguments, wrote the proofs and source, searched the literature and prepared the computational tests and partial Lean verification under the contributor's supervision.
The proofs have not been independently refereed.}

\begin{abstract}
    We determine the decreasing order type of the positive $F$-pure thresholds of diagonal hypersurfaces with isolated singularities in characteristic $p$, allowing any finite number of variables.
    It is $\omega^{p+1}$, so the order alone determines the characteristic.
    We compute the point ranks and show that local standardization fails already for two variables.
    Without the isolation condition the closure has a nonempty perfect first derivative.
    All positive rational points of the closure are attained, and every finite Cartesian power of the closure has Hausdorff dimension zero.
    We also describe the derivatives obtained by prescribing the possible $p$-adic valuations of the exponents.
    A perturbation preserving every Frobenius truncation realizes the unrestricted set of thresholds by hypersurfaces with isolated critical points.
\end{abstract}
\maketitle

\section{Introduction}

Fix a prime $p$ and an algebraically closed field $K$ of characteristic $p$.
We consider the thresholds at the origin of
$$
    f_{\mathbf d}=x_1^{d_1}+\cdots+x_k^{d_k},\qquad k\ge1,\quad d_i\ge2.
$$
Allowing arbitrary nonzero coefficients gives the same thresholds by scaling.
For a nonzero polynomial $f$ vanishing at the origin write
\begin{equation}\label{eq:fpt}
    \begin{split}
        \nu_e(f)&=\max\{s\in\NN:f^s\notin(x_1^{p^e},\ldots,x_k^{p^e})\},\\
        \fpt(f)&=\lim_{e\to\infty}\nu_e(f)/p^e .
    \end{split}
\end{equation}
The limit exists since $\nu_{e+1}\ge p\nu_e$ by Frobenius and $\nu_e<p^e$.
We ask how the order and topology of the set of values depend on the exponents.

Let $1\le n\le\infty$ be an integer or infinity and let $b\in\NN$.
Write $S_{n,b}$ for zero together with the thresholds of the above polynomials satisfying
$$
    k\le n,\qquad r(\mathbf d):=\#\{i:p\mid d_i\}\le b .
$$
Each polynomial has finitely many variables even for $n=\infty$.
For a set $X\subset\R$ write $X'$ for its set of accumulation points, $X^{(0)}=X$ and $X^{(j+1)}=(X^{(j)})'$.
For closed $X$, a point of $X^{(j)}\setminus X^{(j+1)}$ has rank $j$.

\begin{theorem}\label{th:order}
    The set $S_{n,b}$ is compact and well ordered by decreasing size.
    Its positive part has order type
    $$
        \omega^{\min(n,p+b)} .
    $$
    In particular the positive thresholds of diagonal hypersurfaces singular only at the origin have decreasing order type $\omega^{p+1}$ in unrestricted dimension.
    Requiring the critical point itself to be isolated gives $\omega^p$.
\end{theorem}

Indeed the common zero set of the partial derivatives is the coordinate subspace of dimension $r(\mathbf d)$ corresponding to the exponents divisible by $p$.
If this dimension is positive, intersecting with the hypersurface imposes one nonzero equation on that subspace.
The singular locus of the hypersurface scheme thus has dimension $\max(0,r(\mathbf d)-1)$ and is supported at the origin exactly when $r(\mathbf d)\le1$.
This distinction accounts for the two different exponents of $\omega$.

We also examine the rate of approach to a limit.
Following Liu, Meng and Xie \cite[Definition~1.2]{LMX}, a set $X$ is \emph{standardized near} $z$ if in some neighborhood of $z$ it is contained in a finite union of sets
$$
    \{z+c/m:m=1,2,\ldots\},\qquad c\in\R .
$$
It is weakly standardized if this holds at every point of $\overline X\setminus X''$.
The standardization theorem for log canonical thresholds \cite[Theorem~1.3]{LMX} gives this property in fixed dimension, also for the successive derivatives.
The following failure occurs even with a fixed number of variables.

\begin{theorem}\label{th:std}
    The set $S_{n,b}$ is not standardized near any of its positive accumulation points.
    For $n\ge2$ it is not weakly standardized.
    Already the thresholds of $x^d+y^e$ with $p\nmid de$ fail weak standardization at $1/(p+1)$.
\end{theorem}

Finally write $\calT$ for all positive diagonal thresholds without either bound and $\calD=\overline{\calT}$.
The next result shows that the absence of a common bound on $r(\mathbf d)$ changes the structure of the limit set.

\begin{theorem}\label{th:closure}
    The set $\calD'$ is nonempty and perfect, and
    $$
        \calD\cap\Q=\calT\cup\{0\},\qquad
        \calD\setminus\calD'=\calT\cap\term .
    $$
    Every neighborhood of zero contains a Cantor subset of $\calD'$.
    For every integer $s\ge1$ one has $\dimH(\calD^s)=0$.
    The set $\calT$ is also the set of thresholds of the family obtained by replacing $x_i^{d_i}$ by $x_i^{d_i}+x_i^{d_i+1}$ whenever $p\mid d_i$.
    Every member of this family has an isolated critical point at the origin.
\end{theorem}

The dimension statement concerns this particular closed set.
For all isolated hypersurface singularities in varying dimension we obtain an inclusion of $\calD$ in the closure of their thresholds.

\subsection*{Background and method}
Blickle, Musta\c t\u a and Smith \cite[Theorem~1.2]{BMS} proved rationality of limits in bounded dimension and described them using power series.
Sato \cite[Theorem~1.2]{ACC} proved the ascending chain condition for thresholds of ideals on $F$-finite regular local rings of fixed dimension and characteristic.
For principal ideals a general dimension drop at accumulation points fails already in dimension two, while it holds for limits with denominator prime to $p$ by \cite[Theorems~1.3 and 1.4]{Sat}.
For a different restriction on the family see Smith and Vraciu \cite[Theorem~4.2]{SV} on the generic threshold of forms of fixed degree.

We use the digit formula of Hern\'andez \cite[Theorem~3.1]{Her}.
For sums in disjoint groups of variables see also Gonz\'alez Villa, Jaramillo-Velez and N\'u\~nez-Betancourt \cite[Theorem~3.4]{GJN}.
Our starting observation is that each reciprocal $1/d$ uses at least one unit of the digit sum in a column specified by the valuation $v_p(d)$ and a common period.
Moreover, for a rational sum without carries the largest such valuation is visible in the reduced denominator of the sum.
We use this to compute the ranks in Theorem~\ref{th:ranks} and, in Section~\ref{sec:shifts}, to describe the effect of prescribing a set of allowed valuations.
An infinite set of valuations can even give strict descent through every finite derivative before stabilization at the first infinite ordinal.
Section~\ref{sec:size} treats Hausdorff dimension by counting short descriptions of digit blocks.

\section{Truncations and perturbations}

For $0<z\le1$ let $\digit{z}{j}$ be its $j$th digit after the radix point in the base $p$ expansion which is not eventually zero.
For zero we take all digits zero.
Write $\cut{z}{e}$ for truncation to $e$ places, with $\cut{z}{0}=0$.
In particular
$$
    p^e\cut{z}{e}=\lceil p^e z\rceil-1\quad(z>0),\qquad
    p^e\cut{1/d}{e}=\left\lfloor\frac{p^e-1}{d}\right\rfloor .
$$
A finite or countable list of exponents is \emph{carry-free} if at every position the sum of the digits of its reciprocals is at most $p-1$.
For a nonempty such list these sums are already the chosen digits of $\sum_i 1/d_i$.
Indeed all summands are nonnegative, the sum is at most one by summing by columns, and even a single reciprocal has infinitely many nonzero digits.
The empty list represents zero.

\begin{lemma}[Hern\'andez]\label{lem:formula}
    Let $h$ be the first column with digit sum at least $p$ for a finite nonempty list, and put $h=\infty$ in the carry-free case.
    Then
    \begin{equation}\label{eq:carry}
        t(\mathbf d):=\fpt(f_{\mathbf d})=
        \begin{cases}
            \displaystyle\sum_i1/d_i& h=\infty,\\[4pt]
            \displaystyle\sum_i\cut{1/d_i}{h-1}+p^{1-h}& h<\infty .
        \end{cases}
    \end{equation}
    At every level $e$ one has $\nu_e(f_{\mathbf d})=p^e\cut{t(\mathbf d)}{e}$.
\end{lemma}

\begin{proof}
    We recall the digit argument of \cite{Her} for use with varying lists.
    Distinct choices of $s_i$ summing to $s$ give distinct monomials in $f_{\mathbf d}^s$.
    The multinomial coefficient is nonzero modulo $p$ precisely when the $s_i$ add without carries.
    This follows by factoring the power according to the digits of $s$ using Frobenius.
    In each digit the multinomial coefficients of total degree less than $p$ are nonzero.
    Survival in \eqref{eq:fpt} requires $s_i\le p^e\cut{1/d_i}{e}$.

    For $e<h$ all the upper bounds can be used simultaneously.
    For $e\ge h$ the first $h-1$ digits of each $s_i$, padded to length $e$, are bounded as a block by the corresponding prefix of the upper bound.
    The remaining digit sums cannot exceed $p-1$ each.
    Keep the prefixes, reduce the digits in column $h$ to sum to $p-1$, and use one strictly reduced summand for all subsequent digits $p-1$, setting the other subsequent digits to zero.
    This attains the upper bound including when $h=1$.
    Thus the maximizing sum has the first $e$ digits of \eqref{eq:carry}, using the tail of digits $p-1$ after the first $h-1$ places in the second case.
\end{proof}

We will use two immediate consequences.
Appending exponents cannot lower the threshold, by setting the new variables to zero.
Also, if $h>N$, the threshold belongs to the closed interval of length $p^{-N}$ starting at $\sum_i\cut{1/d_i}{N}$.

\begin{proposition}\label{prop:units}
    Let $U_i\in K[x_1,\ldots,x_k]$ have nonzero constant terms and put
    $$
        g=\sum_i x_i^{d_i}U_i .
    $$
    Then $\nu_e(g)=\nu_e(f_{\mathbf d})$ for every $e$.
\end{proposition}

\begin{proof}
    If a monomial of $g^s$ survives, some multinomial choice with nonzero coefficient contributes to it.
    Since its $i$th exponent is at least $d_i s_i$, this choice also survives for $f_{\mathbf d}$.
    Conversely give $x_i$ weight $1/d_i$.
    The part of weight $s$ of $g^s$ is precisely
    $$
        \left(\sum_i U_i(0)x_i^{d_i}\right)^s .
    $$
    Its support is that of $f_{\mathbf d}^s$.
    Terms of larger weight cannot cancel any of these monomials, also after passing to the monomial quotient in \eqref{eq:fpt}.
\end{proof}

For the particular replacement in Theorem~\ref{th:closure}, the partial derivative in each variable is a nonzero scalar times a positive power of that variable.
This proves the assertion about isolated critical points.
The proposition permits the original critical locus to have positive dimension.
Compare the local constancy theorem of Hern\'andez, N\'u\~nez-Betancourt and Witt \cite[Theorem~4.3]{HNW} under a hypothesis on the Jacobian ideal.
The restriction on the added terms matters.
In characteristic two Svoray \cite[Example~3.10]{Svo} shows that adding $x^3y^3$ changes the threshold of $x^5+y^7$ from $1/4$ to $1/3$.
The new term has weight greater than one but lies outside $(x^5,y^7)$.

\section{Limits and the reduced denominator}\label{sec:limits}

We call $a=v_p(d)$ the shift of $d$.
Write $d=p^a m$ with $p\nmid m$.
The digits of $1/d$ are $a$ zeros followed by a purely periodic expansion of $1/m$.
This includes $m=1$, for which all subsequent digits are $p-1$.
For $m>1$ one may take any $L>0$ with $p^L\equiv1\pmod m$ as a period.
If $L>0$ is a multiple of the period, then
\begin{equation}\label{eq:spike}
    \digit{1/d}{a+L}\ge1 .
\end{equation}
Indeed this digit is the last digit of the integer $(p^L-1)/m$, which is prime to $p$.
At every position $j\ge1$ the digit at $j+L$ is at least the digit at $j$.

For a rational $z\in[0,1]$ put $u(z)=v_p(\operatorname{den} z)$, using its reduced denominator.
Its digits are periodic after position $u(z)$, also for the chosen expansions of integers and of elements of $\term$.
For $a\in\NN$ set
$$
    \sigma_a(z)=\digit{z}{a+L}
$$
for sufficiently large multiples $L$ of an eventual period.
Taking common multiples shows that this is independent of the period used.

\begin{lemma}\label{lem:charge}
    In a carry-free list each shift occurs at most $p-1$ times.
    If the sum $z$ is rational, then each shift $a$ satisfies $a\le u(z)$.
    Consequently the list has at most $(u(z)+1)(p-1)$ terms.
    For a nonempty list its largest shift is exactly $u(z)$.
\end{lemma}

\begin{proof}
    For any finite sublist of terms of shift $a$, use a common multiple of their periods in \eqref{eq:spike}.
    This proves the multiplicity bound.
    Suppose a term has shift $a>u(z)$.
    In column $a$ it contributes zero.
    Take a common multiple $L$ of its period, an eventual period of $z$, and the periods of all terms contributing positively in column $a$.
    There are at most $p-1$ such contributors even for an infinite list.
    They retain their contributions in column $a+L$, where the chosen term now contributes positively.
    This contradicts periodicity of $z$.
    The two bounds give finiteness.
    Finally the reduced denominator of a finite sum divides the least common multiple of the denominators.
\end{proof}

\begin{remark}\label{rem:effective}
    For a given positive rational $z$ all its carry-free representations can therefore be listed by a finite search.
    If $l$ terms are still available and the remainder is $y>0$, the next denominator in nondecreasing order lies between $1/y$ and $l/y$.
    For each completed list it suffices to check a common period after the largest shift and the preceding digits.
    This procedure concerns representations as sums without carries.
\end{remark}

Here is the compactness argument used throughout.
A restriction to a set of allowed shifts, a bound on the number of terms and a bound on the number of positive shifts are all inherited by sublists.

\begin{lemma}\label{lem:limits}
    For any combination of these restrictions, let a sequence of distinct thresholds tend to $z$.
    After passage to a subsequence and ordering the exponents in each list, the finite entries which stabilize form a finite or countably infinite carry-free list with sum $z$.
    If the list is finite, then $z$ is zero or lies outside $\term$.
    In this case each sufficiently late list of the subsequence has at least one further exponent and the thresholds approach $z$ from above.
\end{lemma}

\begin{proof}
    The first carry positions tend to infinity, since by \eqref{eq:carry} any bounded set of such positions gives only finitely many values.
    Pad the lists by infinities and pass to a diagonal subsequence so that each entry is eventually constant or tends to infinity.
    For fixed $N$ only denominators $d<p^N$ are visible in the first $N$ columns.
    Once the first carry is beyond $N$, at most $(p-1)N$ terms are visible, since each uses at least one unit of the digit sum.
    Hence these columns eventually coincide with the columns of the stabilized list.
    The list is carry-free and the interval bound after Lemma~\ref{lem:formula} identifies its sum with $z$ as $N$ tends to infinity.

    If the stabilized list is finite it is eventually present in full, and by distinctness a further term is eventually present as well.
    The first additional nonzero digit tends to infinity.
    If $z>0$ belongs to $\term$, the digits of $z$ eventually equal $p-1$.
    The first additional digit then produces a carry, and \eqref{eq:carry} gives exactly $z$, a contradiction.
    Monotonicity under appending terms proves the last assertion.
\end{proof}

An accumulation point of the closure of a set of real numbers is already a limit of distinct points of that set.
It follows from Lemmas~\ref{lem:charge} and \ref{lem:limits} that every rational accumulation point of $\calT$ other than zero is attained by a finite carry-free list and lies outside $\term$.
Conversely an infinite carry-free list gives an irrational limit of its strictly increasing finite partial sums.

\section{Point ranks and order type}

We first describe an extension of a carry-free list.
Let $z$ be its sum and suppose that the list is finite and that either $z=0$ or $z\notin\term$.
For any fixed $a\ge0$ and sufficiently large multiples $L$ of an eventual period of $z$, append the exponent
\begin{equation}\label{eq:extension}
    p^a(p^L-1).
\end{equation}
The new reciprocal has ones exactly at $a+jL$, $j\ge1$.
If $\sigma_a(z)=p-1$, a carry occurs at $a+L$ and the new threshold is strictly greater than $z$, since the digits from there on were not all $p-1$.
If $\sigma_a(z)<p-1$, the new list is carry-free.
Its sum is outside $\term$ for $L$ sufficiently large, since there are at least two positions with a digit less than $p-1$ in each late block of length $L$ before the addition.
In both cases the new thresholds tend to $z$ from above.
In the carry-free case, for any fixed finite set of shifts $B$ and $L>\max(B\cup\{a\})$, the eventual digits $\sigma_c$ for $c\in B$ increase by one at $c=a$ and are unchanged elsewhere.

\begin{theorem}\label{th:ranks}
    In $S_{n,b}$ every positive element of $\term$ is isolated.
    For the other points $z$, including zero, one has
    \begin{equation}\label{eq:rank}
        \rk(z)=\max_{\mathbf d}
            \min\{n-k,\ p+b-\sigma_0(z)-r(\mathbf d)\} ,
    \end{equation}
    where the maximum is over the allowed carry-free representations of $z$ of length $k$.
    For $n=\infty$ omit the term $n-k$.
\end{theorem}

\begin{proof}
    By Lemma~\ref{lem:charge} a carry-free list has at most $p-1$ terms of shift zero.
    The bound $b$ therefore makes every stabilized list in Lemma~\ref{lem:limits} finite.
    This proves compactness, the isolation assertion and the absence of an infinite strictly increasing sequence.
    Each positive point outside $\term$ has a carry-free representation by Lemma~\ref{lem:formula}.

    For $q\ge1$ we prove that membership in the $q$th derivative is equivalent to being zero or outside $\term$ and having an allowed carry-free representation with
    \begin{equation}\label{eq:budgets}
        k+q\le n,\qquad \sigma_0(z)+r(\mathbf d)+q\le p+b .
    \end{equation}
    For necessity at $q=1$, the stabilized list has room for a further entry and $\sigma_0(z)\le p-1$.
    For the induction step take distinct points of the $q$th derivative converging to $z$ and use representations satisfying \eqref{eq:budgets}.
    Pass to a stabilized list as before.
    Each approximating list eventually contains an additional term.
    If the additional term has positive shift it increases the count $r$.
    If it has shift zero it increases $\sigma_0$ by at least one by \eqref{eq:spike}.
    For this comparison use a sufficiently large common multiple of the periods in the two finite lists, separately for each approximant.
    No digit can decrease.
    This gives \eqref{eq:budgets} for $q+1$ at the limit.

    For sufficiency at $q=1$, use \eqref{eq:extension} with $a=0$, allowing a carry.
    For $q\ge2$ and $\sigma_0(z)<p-1$ the same choice increases $\sigma_0$ by one and leaves $r$ unchanged.
    If $\sigma_0(z)=p-1$, then \eqref{eq:budgets} implies $r<b$.
    Choose a positive $a$ with $\sigma_a(z)<p-1$, possible since the expansion is not eventually $p-1$.
    The extension increases $r$ by one and leaves $\sigma_0$ unchanged.
    Both constructions give points outside $\term$ satisfying the conditions for $q-1$.
    This proves the equivalence and hence \eqref{eq:rank}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:order}]
    The preceding proof gives the well-ordering, since a nonempty subset without a greatest real element would admit a strictly increasing sequence.
    The point zero has rank $m=\min(n,p+b)$.
    Every nonempty carry-free list has $k\ge1$ and $\sigma_0+r\ge1$, so zero is the unique point of rank $m$.

    For clarity, let a compact subset of the line be well ordered in decreasing order, with its minimum the unique point of highest rank $m\ge1$.
    If $m=1$, the remaining points form a decreasing sequence tending to the minimum.
    If $m>1$, the points of rank $m-1$ form such a sequence $y_1>y_2>\cdots$ by applying the first case to the $(m-1)$st derivative.
    Divide the set above the minimum into the block ending at $y_1$ and the subsequent blocks $[y_j,y_{j-1})$ intersected with the set.
    The blocks are relatively clopen since each $y_j$ has a gap immediately below it.
    Each has its minimum as the unique point of rank $m-1$.
    By induction each has type $\omega^{m-1}+1$.
    Their ordinal sum has type $\omega^m$, as claimed.
\end{proof}

For finite $n$, $S_{n,b}$ is also the closure obtained using exactly $n$ variables with the same bound $b$.
Indeed one can pad a list by exponents prime to $p$ tending to infinity.
An existing first carry is eventually unchanged and otherwise arbitrarily long prefixes are preserved.
The same reasoning applies to the empty list.

\section{Failure of local standardization}\label{sec:std}

We give the mechanism first in a two-variable example.
Take $z=1/(p+1)$, whose digits alternate between $0$ and $p-1$.
For odd $i\ge3$ the digits of $1/(p^i-1)$ first meet a full column in position $2i$.
The corresponding threshold is
\begin{equation}\label{eq:example}
    \fpt(x^{p+1}+y^{p^i-1})
       =z+p^{-i}+\frac{p}{p+1}p^{-2i}.
\end{equation}
Indeed after the first $2i-1$ digits the remaining tail of $z$, rescaled to the unit interval, is $p/(p+1)$.
The constant multiplying $p^{-2i}$ in \eqref{eq:example} is therefore $p(1-p/(p+1))$.

\begin{lemma}\label{lem:gaps}
    Let $\lambda>0$ be rational.
    For a fixed $c\in\R$ only finitely many positive integers $q$ satisfy
    $$
        \frac1q+\frac{\lambda}{q^2}=\frac{c}{m}
    $$
    for some positive integer $m$.
\end{lemma}

\begin{proof}
    A solution requires $c$ to be positive and rational.
    Write $\lambda=A/B$ and $c=C/D$ with positive integer entries.
    Then $Dm(Bq+A)=CBq^2$, so $Bq+A$ divides $C(Bq)^2$ and hence $CA^2$.
    In particular $q\le CA^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:std}]
    Let $z>0$ be an accumulation point.
    By Theorem~\ref{th:ranks} it has a carry-free representation with room for one more term of shift zero and is outside $\term$.
    Fix an eventual period $T$ of $z$.
    Choose a residue class of $i$ modulo $T$ with $\digit{z}{i}<p-1$ for large $i$.
    Fix $h\ge1$ so that $\digit{z}{2i-h}>0$ on this progression for large $i$.
    This is possible since the period contains a positive digit.

    Write $j=2i-h$, $q=p^i$ and $c_0=(p-1)p^h+1$.
    Append the exponent $d=q-c_0$, prime to $p$ for all large $i$.
    The identity
    $$
        \frac{1}{q-c_0}
          =\frac1q+\frac{c_0}{q^2}
                    +\frac{c_0^2}{q^2(q-c_0)}
    $$
    gives $p^j/d=p^{i-h}+p-1+p^{-h}+o(1)$.
    Thus the first $j$ digits of $1/d$ are zero except for a one at $i$ and $p-1$ at $j$.
    The first carry occurs at $j$.
    Put $\theta=p^{j-1}(z-\cut{z}{j-1})$.
    This number is constant for all sufficiently large $i$ in the progression, since $j$ has a fixed residue modulo $T$.
    It is rational and strictly less than one.
    By \eqref{eq:carry}, the new threshold exceeds $z$ by
    $$
        p^{-i}+(1-\theta)p^{1-j}
        =\frac1q+\frac{(1-\theta)p^{h+1}}{q^2}.
    $$
    Lemma~\ref{lem:gaps} excludes a finite union of reciprocal sequences.

    For $n\ge2$ the rank of zero is at least two, so there is a positive point of rank one.
    Such a point lies outside $S_{n,b}''$.
    For $S_{2,0}$ the point in \eqref{eq:example} has rank one by \eqref{eq:rank}, and the displayed approximants themselves use exactly two variables.
    Hence the two-variable family also fails weak standardization there.
\end{proof}

This last conclusion uses the rank within the indicated family.
Failure of standardization near a given point passes to larger sets containing the approximants, but the point may then belong to the second derivative.

\section{Prescribing the valuations of the exponents}\label{sec:shifts}

We now allow an arbitrary nonempty set $A\subseteq\NN$ of shifts and arbitrarily many variables.
Let $\calT_A$ consist of the positive thresholds with all $v_p(d_i)\in A$, and put $D_A=\overline{\calT_A}$.
Call a rational point $z$ \emph{admissible} for $A$ if it is zero or is outside $\term$ and has a finite carry-free representation using shifts in $A$.
For such points put
\begin{equation}\label{eq:capacity}
    c_A(z)=\sum_{a\in A}(p-1-\sigma_a(z))\in\NN\cup\{\infty\}.
\end{equation}
This counts the units still available in the indicated columns of the eventual period.

\begin{theorem}\label{th:shifts}
    The rational part of $D_A$ is $\calT_A\cup\{0\}$.
    Its irrational part consists exactly of the sums of infinite carry-free lists with shifts in $A$.
    For every integer $q\ge1$ one has
    \begin{equation}\label{eq:derived}
        D_A^{(q)}=(D_A\setminus\Q)
             \ \cup\ \{z\text{ admissible for }A:c_A(z)\ge q-1\}.
    \end{equation}
    The intersection $D_A^{(\omega)}$ of all finite derivatives is perfect.
    If $A$ is finite, then $\calT_A$ is well ordered in decreasing order with type
    $$
        \omega^{1+(p-1)|A|}.
    $$
    If $A$ is infinite, then $D_A^{(\omega)}$ contains zero.
\end{theorem}

\begin{proof}
    The assertions about rational and irrational points follow from Lemmas~\ref{lem:charge} and \ref{lem:limits}.
    Zero is a limit of single reciprocals of any one allowed shift.
    For $q=1$ the only additional assertion needed is that each admissible point can be approached by distinct thresholds.
    Use \eqref{eq:extension} with any $a\in A$.

    We first identify a perfect subset $P$ of $D_A'$.
    Take all irrational points and all admissible points with $c_A(z)=\infty$.
    For an infinite carry-free list each finite partial sum has infinitely many shifts left at which $\sigma_a<p-1$.
    Indeed the remaining terms have infinitely many different shifts by Lemma~\ref{lem:charge}.
    For each of these shifts, comparison with one further term at a common multiple of the periods proves the assertion by \eqref{eq:spike}.
    In particular no positive partial sum is in $\term$.
    Thus the partial sums belong to $P$.

    For a rational $z\in P$ take two distinct shifts $a,b$ with $\sigma_a(z),\sigma_b(z)<p-1$.
    For arbitrarily large multiples $L$ of the period with $L>|a-b|$, the two residue classes are disjoint modulo $L$.
    At least one of the classes leaves infinitely many available shifts outside it.
    Use its representative, $a$ or $b$, in \eqref{eq:extension}.
    Only the eventual digits in this residue class change.
    This gives distinct points of $P$ approaching $z$.

    To see closedness and obtain the upper bounds, consider any rational $z\in D_A'$ with $c_A(z)<\infty$.
    In a sequence of distinct points of $D_A'$ converging to $z$, choose carry-free lists for the points, possibly infinite.
    The stabilization argument of Lemma~\ref{lem:limits} works verbatim for these lists, since each prefix contains only finitely many visible entries.
    The stabilized list is finite by Lemma~\ref{lem:charge}.
    Along the extracted subsequence, each list eventually contains it and at least one additional term.
    Every additional term of shift $a$ requires $\sigma_a(z)<p-1$ by \eqref{eq:spike} applied at a common multiple with the periods of the stabilized terms.
    Only finitely many shifts satisfy this, so the approximating lists are themselves finite by the multiplicity bound.
    Comparing eventual digits at a common period gives
    $$
        c_A(z_{\ell})\le c_A(z)-1
    $$
    for these approximants.
    This rules out a sequence in $P$ converging to $z$.
    Since $D_A'$ is closed, $P$ is closed as well.
    The preceding constructions show that $P$ has no isolated points.

    Now induct on $q$ in \eqref{eq:derived}.
    Points in $P$ survive every derivative.
    At a rational point of finite $c_A$, the preceding inequality proves necessity for the next derivative.
    Conversely if $q\ge1$ and $q\le c_A(z)<\infty$, choose one available shift for \eqref{eq:extension}.
    Take $L$ larger than all the finitely many available shifts.
    Exactly one unit is used in \eqref{eq:capacity}, since every other available shift lies in a different residue class and a full column cannot be increased in a carry-free extension.
    The approximants belong to the $q$th derivative by induction.
    This proves \eqref{eq:derived} and identifies $P$ with $D_A^{(\omega)}$.

    For finite $A$, infinite lists are impossible, accumulation is only from above, and zero has rank $1+(p-1)|A|$.
    Each positive admissible point has strictly smaller rank by \eqref{eq:spike} applied to one term.
    The order argument of Theorem~\ref{th:order} applies.
    For infinite $A$ we have $c_A(0)=\infty$.
\end{proof}

\begin{example}\label{ex:factorial}
    Take $A=\{0\}\cup\{j!:j\ge1\}$.
    For $L\ge2$ the number
    $$
        z_L=(p-1)/(p^L-1)
    $$
    is represented by $p-1$ terms of shift zero.
    Its digits are $p-1$ in the multiples of $L$ and zero elsewhere.
    Its rank is therefore
    $$
        1+(p-1)\#\{a\in A:L\nmid a\}.
    $$
    This is finite since $L$ divides $j!$ for $j\ge L$, and is unbounded as $L$ runs through primes.
    Thus $D_A^{(q)}\ne D_A^{(q+1)}$ for every finite $q$, while $D_A^{(\omega)}$ is nonempty and perfect.
\end{example}

\begin{proof}[Proof of the topological assertions in Theorem~\ref{th:closure}]
    Take $A=\NN$.
    For each admissible point there is an available residue class in the eventual period, so $c_A(z)=\infty$.
    Thus $\calD'=\calD''$, and \eqref{eq:derived} proves the two asserted identities.

    For an explicit Cantor set put
    $$
        d_j=p^{2^j}(p^{2^{j+1}}-1),\qquad j\ge0 .
    $$
    The ones of $1/d_j$ occur at $2^j+\ell 2^{j+1}$ for $\ell\ge1$.
    These sets of positions are disjoint, since their elements have distinct $2$-adic valuations for different $j$.
    They also omit all powers of two.
    Hence
    $$
        (\epsilon_j)_{j\ge0}\ \longmapsto\
            \sum_{j\ge0}\epsilon_j/d_j,\qquad \epsilon_j\in\{0,1\},
    $$
    is injective, including for $p=2$.
    Summability gives continuity on the compact product space.
    Its image lies in $\calD$ by finite truncation and is perfect.
    Fixing sufficiently many initial entries to zero gives such a set in any neighborhood of zero.
\end{proof}

\section{Hausdorff dimension}\label{sec:size}

The proof must control infinitely many possible denominators.
We encode a reciprocal by a sparse block in its periodic part.
The position of this block within the period will not be needed.

\begin{lemma}\label{lem:block}
    Let $d=p^a m<p^M$, $p\nmid m$, and let $\mu$ be the proportion of nonzero digits in a period of the periodic part of $1/d$.
    There is a block of length $2M+1$ in this part with at least one and at most $(2M+1)\mu$ nonzero digits.
    Any such block determines $m$ among all possible reduced denominators less than $p^M$.
\end{lemma}

\begin{proof}
    Average the count over a full period of starting positions.
    A shift in the periodic part gives the expansion of a reduced fraction $c/m\in(0,1]$ since multiplication by $p$ preserves coprimality with $m$.
    For $m=1$ the fraction is one.
    Two distinct reduced fractions with denominators less than $p^M$ differ by more than $p^{-2M}$, whereas a block as a prefix specifies a closed interval of length $p^{-(2M+1)}$.
    Comparison with zero also excludes an all-zero block.
\end{proof}

\begin{proof}[Proof of the dimension assertion in Theorem~\ref{th:closure}]
    For one carry-free list, write $t_i=\min\{t:p^t>d_i\}$ for the first visible position and let $\mu_i$ be the proportion in Lemma~\ref{lem:block}.
    For each finite sublist, average over a common period beyond all its shifts.
    At most $p-1$ entries in any column are nonzero.
    Thus $\sum_i\mu_i\le p-1$, also for countable lists.

    For $j\ge0$ put
    $$
        J_j=\{i:2^{j-1}<t_i\le2^j\},\qquad
        \delta_j=\sum_{i\in J_j}\mu_i .
    $$
    We have $|J_j|\le(p-1)2^j$ by counting the first nonzero digits.
    For each $i\in J_j$ use Lemma~\ref{lem:block} with $M=2^j$, writing $h_i$ for the number of nonzero digits in the chosen block.
    Then
    $$
        |J_j|\le\sum_{i\in J_j}h_i\le(2^{j+1}+1)\delta_j .
    $$
    Encode the size of the group, followed for each entry by $a_i=v_p(d_i)$, $h_i$, and the positions and values of the $h_i$ nonzero digits.
    Each field has a fixed length for that $j$ of at most $C_p(j+1)$ bits, since $a_i\le 2^j$ and all the other fields have the indicated bounds.
    Use nondecreasing order of denominators.
    The code determines all denominators in the group by the lemma.

    The groups through $j=n$ determine the first $2^n$ digits of the sum.
    Their total code length is bounded, after enlarging $C_p$, by
    \begin{equation}\label{eq:bits}
        B_n=C_p\left((n+1)^2+\sum_{j=0}^n(j+1)2^j\delta_j\right).
    \end{equation}
    For every list one has
    $$
        \sum_{n\ge0}\frac{B_n}{(n+1)2^n}<\infty .
    $$
    Indeed the coefficient of $\delta_j$ after interchanging sums is at most $2C_p$.

    For a tuple of $s$ sums concatenate the descriptions, which can be parsed since at each scale the group sizes and the block counts are given.
    The sum $B_n^*$ of the $s$ bounds still satisfies the last summability estimate.
    Consequently
    $$
        \liminf_{n\to\infty}\frac{B_n^*}{2^n}=0
    $$
    by divergence of the harmonic series.
    This gives simultaneous short descriptions for the coordinates even though the subsequence of scales can depend on the tuple.

    Given $t>0$, take $\eta>0$ with $2^\eta<p^t$.
    At scale $n$, codes of length at most $\eta 2^n$ specify at most $2^{\eta 2^n+1}$ cubes of side $p^{-2^n}$.
    Every tuple belongs to such cubes infinitely often.
    The sum over $n$ of the $t$th powers of their diameters is bounded by
    $$
        2s^{t/2}\sum_{n\ge0}(2^\eta p^{-t})^{2^n}<\infty .
    $$
    The tails of this cover prove zero $t$-dimensional Hausdorff measure.
    The remaining points of $\calD$ lie in the countable set $\term$ by Theorem~\ref{th:shifts}.
    Fixing any such coordinates and using the argument on the others gives a countable union of sets of dimension zero.
\end{proof}

\begin{corollary}\label{cor:field}
    The subfield of $\R$ generated by $\calD$ has the cardinality of the continuum and Hausdorff dimension zero.
\end{corollary}

\begin{proof}
    It contains the Cantor set above.
    It is a countable union of images of subsets of finite powers of $\calD$ by rational functions with rational coefficients.
    On the open set where its denominator does not vanish, each function is Lipschitz on each of a countable covering by closed balls contained in that open set.
    The dimension assertion follows from Theorem~\ref{th:closure}.
\end{proof}

\subsection*{Formal verification}
In \texttt{E008Digits.lean} we derive the digit inequalities in Lemma~\ref{lem:charge} from the integer quotient formula for reciprocal digits.
For an arbitrary indexed family, assume that finite column sums are bounded by the stated digit and that some finite sum attains it in every column.
If the digits are those of a positive rational $b/(p^u m)$ with $p\nmid m$, Lean proves that all shifts are at most $u$ and the family has at most $(u+1)(p-1)$ members.
It also verifies the integer bound in Lemma~\ref{lem:gaps}.
The links to real expansions and polynomial thresholds, the derivative arguments and the dimension estimate are outside the formalization.

\end{document}